\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P18},pdfsubject={DOI: 10.5281/zenodo.23355723},pdfkeywords={CF Dependence, P18, 10.5281/zenodo.23355723}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\lcm}{\operatorname{lcm}}
\title[Rational moment algebras]{Rational moment algebras: spectral reconstruction, factorization and arithmetic rigidity}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355723}{10.5281/zenodo.23355723}.}
\date{13 October 2026}
\begin{document}
\begin{abstract}
We consider rational characteristic functions that admit finite
symmetric Laplace-mixture representations with simple poles and positive
residues. Such positivity does not by itself imply rational factorization;
moment rank and rational splitting remain different properties. A general
positive rational characteristic function need not belong to this class. Residue weights make the Hankel determinant measure a
numerator--denominator resultant, whereas equal spectral weights recover
a polynomial discriminant. Both observations reconstruct the same finite
rational algebra, whose idempotents describe disjoint rational pole
partitions. For integral logarithmic-derivative selectors on a real simple
spectrum, we prove a sharp discriminant-quantized variance gap and a
Smith-denominator bound that turns sufficiently accurate local data into
an actual factor. The associated local covering can be exponential, as illustrated by
Swinnerton--Dyer families. An everywhere locally soluble factor-degree
layer can fail globally, as an explicit biquadratic example shows; a
fixed-divisor obstruction alone cannot detect that failure. Finally, arithmetic specializations of a
Chebyshev--Lucas pencil give smooth positive families with densely
opposite rational splitting types and discontinuous minimum radii for
rational Fourier contacts. These results distinguish exact algebraic
reconstruction from robust arithmetic classification; they do not assert
a new general-purpose factorization algorithm.
\end{abstract}
\maketitle

\section{The question and the common algebra}\label{sec:intro}
A positive spectral representation is often introduced to make a
polynomial problem geometric. There are two possible losses of information.
The chosen observation can cancel some poles, and a positive fractional
selection of the remaining poles need not be a rational factor.
The aim of this paper is to identify these two losses precisely and to
separate them from collision of the poles themselves.

Our starting point is a rational function
\[
 \Phi(t)=\frac{Q(0)P(-t^2)}{P(0)Q(-t^2)}
        =\sum_{j=1}^{s}w_j\frac{r_j}{r_j+t^2},
 \qquad r_j>0,\quad w_j>0,\quad\sum_jw_j=1.
\]
The roots of $P$ and $Q$ will interlace. The continuous probability law
with characteristic function $\Phi$, the finite spectral law
$\sum_jw_j\delta_{1/r_j}$, and the equal-weight law on the polynomial roots
are not the same measure. Their roles are kept separate throughout.

The common object is the rational algebra of functions on the spectral
nodes. A residue observation and the normalized regular trace are two
linear functionals on this one algebra. A single Vandermonde factorization
explains both the recovery operator and the two determinant formulas
\[
 \det H_{\rm res}=(-1)^{s(s-1)/2}
 \frac{\Res(P,Q)}{P(0)^sQ(0)^{s-1}},\qquad
 \det H_{\rm tr}=\frac{\disc Q}{s^sQ(0)^{2s-2}}.
\]
Thus an invertible moment matrix does not by itself certify either
separability of a reduced denominator or irreducibility over $\Q$.

We then change from inverse poles to the roots of a monic integral
polynomial $f$. A factor $g$ defines the integral polynomial
$R=(f/g)g'$. Conversely, an arbitrary integral $R$ determines the rational
algebra element $R/f'$ and spectral values $\theta_i$.
When $0\le\theta_i\le1$, the defect
$D=\sum_i\theta_i(1-\theta_i)$ measures fractional, rather than binary,
selection. Its vanishing is exactly factorization. The discriminant
controls its arithmetic spacing; the inverse trace matrix controls a
sufficient local precision for forcing its vanishing. The last sections
explain why this does not eliminate the global arithmetic problem and
show the resulting distinction in a smooth family of characteristic
functions.

\subsection*{Relation to prior work}
Finite-rank Hankel reconstruction, multiplication operators and spectral
idempotents are classical. Mourrain \cite[Sections~1.1, 3.2 and~4]{Mourrain}
gives a substantially more general multivariate framework. The flat
extension theorem of Laurent--Mourrain \cite[Theorem~1.4]{LM} addresses
moment extension on general monomial sets; our known-support,
capacity-constrained selector question is more specific. Positive residues
and finite Stieltjes representations also have a classical Pad\'e context;
see \cite[Section~2]{Ou}. The use of $fg'/g$ for recombining local factors
is explicit in Belabas--van Hoeij--Kl\"uners--Steel
\cite[Section~3.1]{BvHKS}.
We do not claim these constructions anew. Our focus is their precise
arithmetic normalization in a characteristic-function model, quantitative
integral-selector rigidity, and limitations visible within one positive
polynomial pencil. Numerical stabilization of Prony reconstruction is a
different question; see, for example, \cite{PenaSauer}.

The companion paper \cite{P09} supplies the real interlacing geometry of
the Chebyshev--Lucas pencil, and \cite{P14} supplies its arithmetic
specializations. Those proofs are not repeated here. Conversely, neither
of those papers needs our probabilistic interpretation to prove its own
results. Observation design and constrained synthesis are separate from the
arithmetic identifiability studied here.

\section{Two observations of one finite spectrum}\label{sec:spectrum}
The positive mixture will first be obtained without factoring $Q$ over
$\Q$. Its poles need not be rational, and neither need the individual
weights.

\begin{proposition}[Interlacing gives a rational Laplace mixture]\label{prop:mixture}
Let $P,Q\in\Q[x]$ have degrees $s-1,s$, $s\ge2$, with simple positive
roots in the strict order
\[
 0<r_1<a_1<r_2<\cdots<a_{s-1}<r_s,
\]
where the $r_j$ are the roots of $Q$. Then
\begin{equation}\label{eq:mixture}
\begin{aligned}
 \Phi(t)&=\frac{Q(0)}{P(0)}\frac{P(-t^2)}{Q(-t^2)}
 =\sum_{j=1}^s w_j\frac{r_j}{r_j+t^2},\\
 w_j&=-\frac{Q(0)}{P(0)}\frac{P(r_j)}{r_jQ'(r_j)}>0,
 \qquad \sum_jw_j=1.
\end{aligned}
\end{equation}
It is the characteristic function of the density
$\sum_jw_j\sqrt{r_j}e^{-\sqrt{r_j}|x|}/2$.
Its normalized even moments are rational and equal
\begin{equation}\label{eq:moments}
 M_k=\frac{\mathbb E X^{2k}}{(2k)!}=\sum_jw_jr_j^{-k},
 \qquad k\ge0.
\end{equation}
The function $y\mapsto\Phi(\sqrt y)$ is completely monotone and
operator-decreasing on nonnegative self-adjoint matrices.
\end{proposition}
\begin{proof}
Scaling $P$ and $Q$ separately does not change $\Phi$, so take both
monic for the sign check. Then $Q(0)/P(0)<0$, while
$P(r_j)$ and $Q'(r_j)$ have the same sign. The residue of
$P(-y)/Q(-y)$ at $y=-r_j$ is $-P(r_j)/Q'(r_j)$.
Partial fractions give \eqref{eq:mixture}; evaluation at zero gives the
sum of the weights. Direct integration gives the Laplace characteristic
function and its even moments. Equivalently,
$\Phi(\sqrt y)=\sum_{k\ge0}(-1)^kM_ky^k$ near zero, proving rationality
from the rational coefficients and $P(0)Q(0)\ne0$.
Finally
\[
 (-1)^k\frac{d^k}{dy^k}\Phi(\sqrt y)
   =k!\sum_j\frac{w_jr_j}{(r_j+y)^{k+1}}>0.
\]
For nonnegative self-adjoint matrices $A\preceq B$,
$(r_jI+A)^{-1}\succeq(r_jI+B)^{-1}$; positive summation proves the
operator statement.
\end{proof}

We now isolate the only matrix calculation used in the reconstruction.
It also makes clear which information belongs to the support and which
to the observation.

\begin{lemma}[A finite algebra and its observation form]\label{lem:algebra}
Let $z_1,\ldots,z_s$ be distinct real numbers and $w_j>0$.
Suppose the moments $M_k=\sum_jw_jz_j^k$, $0\le k\le2s-1$, are
rational. Set
\begin{equation}\label{eq:operators}
 H_0=(M_{i+j})_{0\le i,j<s},\qquad
 H_1=(M_{i+j+1})_{0\le i,j<s},\qquad T=H_0^{-1}H_1.
\end{equation}
Then $H_0$ is positive definite, $T$ is rational and $H_0$-self-adjoint,
and $e_0$ is cyclic for $T$. Its characteristic and minimal polynomial
are both $\prod_j(z-z_j)$. In particular this polynomial is rational.
For the algebra $\mathcal A=\Q[T]$, the observation is
$\ell(a)=\sum_jw_ja(z_j)$ and has a unique representation
$\ell(a)=\Tr_{\mathcal A/\Q}(\tau a)$ with $\tau\in\mathcal A$.
Moreover
\begin{equation}\label{eq:gramdet}
 \det H_0=\left(\prod_jw_j\right)
             \prod_{i<j}(z_i-z_j)^2.
\end{equation}
\end{lemma}
\begin{proof}
Let $V=(z_j^i)_{0\le i<s,1\le j\le s}$ and $W=\diag(w_j)$.
Then $H_0=VWV^t$ and $H_1=VW\diag(z_j)V^t$. Thus
$T=(V^t)^{-1}\diag(z_j)V^t$. Positivity and the determinant formula
follow. The evaluation vector of $e_0$ is $(1,\ldots,1)^t$, so
$e_0,Te_0,\ldots,T^{s-1}e_0$ evaluate to the columns of a nonsingular
Vandermonde matrix. In fact these vectors are the standard coefficient
basis; $T$ is multiplication by $z$ in that basis. This proves cyclicity
and the stated polynomials. The regular trace form on $\mathcal A$ is
nondegenerate: its Gram matrix in this basis is $VV^t$, with nonzero
determinant. Hence every rational linear functional is represented
uniquely by that form. The first $s$ moments define $\ell$ rationally,
and in splitting coordinates its representing element has values $w_j$.
Finally $H_0T=H_1$ is symmetric, proving self-adjointness.
\end{proof}

The number of moments here is exact for this construction: $H_0$ uses
$M_0,\ldots,M_{2s-2}$, and $H_1$ also needs $M_{2s-1}$.
The result is uniqueness within the class with at most $s$ distinct
spectral atoms and nonzero weights: invertibility forces exactly $s$,
the polynomial fixes the nodes, and Vandermonde inversion fixes the
weights. No uniqueness among arbitrary probability measures from this
finite list is asserted.

The determinant identities below are specializations of classical
Hankel--resultant and Hermite--Sylvester power-sum formulas;
see~\cite{HoltzTyaglov}. Our contribution is their coordinated
application to two different positive spectral observations.

\begin{theorem}[Cancellation and discriminant are different observations]\label{thm:determinants}
Under Proposition~\ref{prop:mixture}, the residue moment matrix satisfies
\begin{equation}\label{eq:resdet}
 \det H_0=(-1)^{s(s-1)/2}
       \frac{\Res(P,Q)}{P(0)^sQ(0)^{s-1}}.
\end{equation}
For any rational $Q$ of degree $s$ with simple positive roots, the
independently defined observation
\begin{equation}\label{eq:equalobs}
 \Psi_Q(t)=1+\frac{t^2}{s}\frac{Q'(-t^2)}{Q(-t^2)}
          =\frac1s\sum_j\frac{r_j}{r_j+t^2}
\end{equation}
is a rational Laplace-mixture characteristic function, and its moment
matrix has determinant
\begin{equation}\label{eq:tracedet}
 \det H_{\rm tr}=\frac{\disc Q}{s^s Q(0)^{2s-2}}.
\end{equation}
Both observations reconstruct the same algebra
\begin{equation}\label{eq:reciprocal}
 \mathcal A\simeq\Q[z]/(\widehat Q),\qquad
 \widehat Q(z)=\frac{z^sQ(1/z)}{Q(0)}.
\end{equation}
\end{theorem}
\begin{proof}
Write $b=\operatorname{lc}Q$ and $h=s(s-1)/2$.
The root identities, including their leading coefficients, are
\[
\begin{aligned}
 \prod_jr_j&=(-1)^s\frac{Q(0)}b,\qquad
 \prod_jP(r_j)=\frac{\Res(Q,P)}{b^{s-1}},\\
 \prod_jQ'(r_j)&=(-1)^h b^{2-s}\disc Q.
\end{aligned}
\]
The order of the resultant can be reversed since $s(s-1)$ is even.
Multiplying the weights in \eqref{eq:mixture} therefore gives
\[
 \prod_jw_j=(-1)^h
 \frac{Q(0)^{s-1}\Res(P,Q)}{P(0)^s\disc Q}.
\]
The reciprocal Vandermonde satisfies
\[
 \prod_{i<j}(r_i^{-1}-r_j^{-1})^2
      =\frac{\disc Q}{Q(0)^{2s-2}}.
\]
Now apply Lemma~\ref{lem:algebra}; the discriminant cancels from the
residue formula. For \eqref{eq:equalobs}, logarithmic differentiation
of $Q$ gives the displayed equal weights. The same lemma, with every
weight $1/s$, gives \eqref{eq:tracedet}. Its spectrum and that of the
residue observation are the same reciprocal roots; their monic
polynomial is \eqref{eq:reciprocal}. In particular
$\disc\widehat Q=\disc Q/Q(0)^{2s-2}$ by the same reciprocal
Vandermonde identity.
\end{proof}

\subsection*{A concrete pencil and a diagnostic pair}
Write
\begin{equation}\label{eq:pencil}
 A_{n,q}(x)=\sum_{j=0}^{\lfloor(n-1)/2\rfloor}
                  (-1)^j\binom n{2j+1}x^j-q,\qquad n\ge3.
\end{equation}
The full strict positive interlacing interval $I_n$ for $A_{n,q}$ and
$A_{n+2,q}$, including $[-1,1]$, is proved in
\cite[Theorem~4.2 and Corollary~4.3]{P09}. In particular neither constant
term vanishes on $I_n$. The residue-and-sign proof of
Proposition~\ref{prop:mixture} works over real coefficients on
\emph{all} of $I_n$, not only on $[-1,1]$, and gives
\[
 \Phi_{n,q}(t)=\frac{n+2-q}{n-q}
                      \frac{A_{n,q}(-t^2)}{A_{n+2,q}(-t^2)}.
\]
For rational $q$ all normalized moments are rational. Expansion at zero
also gives
\[
 \operatorname{Var}(X_{n,q})=
 2\left(\frac{\binom{n+2}{3}}{n+2-q}
       -\frac{\binom n3}{n-q}\right),
\]
which equals $(4n-2)/3$ at $q=0$ and $4n/3$ at $q=1$.
For the pair $P=3-q-x$, $Q=x^2-10x+5-q$, direct substitution into the
proved identities gives
\[
 \det H_0=\frac{16-3q-q^2}{(3-q)^2(5-q)},\quad
 \disc Q=4(q+20),\quad
 \det H_{\rm tr}=\frac{q+20}{(5-q)^2}.
\]
Thus at $q=1$ the three quantities are $3/4,84,21/16$; at $q=1/2$
they are $38/75,82,82/81$.
Modulo $7$ the first denominator has a double root but its residue
moment matrix remains invertible. Modulo $19$ the second denominator
is separable but its residue observation loses a pole. These are two
different failures, not conflicting tests of a single invariant.

\begin{corollary}[Good reduction and the factor-degree data]\label{cor:reduction}
Suppose $P,Q$ are integral at a prime $p$, with $P(0),Q(0)$ and the
leading coefficient of $Q$ units and $\deg\overline Q=s$. Then
\[
 \rank\overline H_0=s-\deg\gcd(\overline P,\overline Q).
\]
For the equal-weight observation assume additionally that
$\overline Q$ is separable and $p\nmid s$; the corresponding matrix
is invertible exactly when the displayed discriminant is a unit.
If, in addition, the residue observation has no cancellation and
$\overline Q$ is separable, the recovered algebra modulo $p$
is a product of finite fields. If their degrees are
$d_1,\ldots,d_b$, then
\[
 u_k:=\dim_{\F_p}\ker(\mathrm{Frob}^k-I)=\sum_i\gcd(k,d_i).
\]
The numbers $c_e$ of factors whose degrees are \emph{multiples} of $e$
and the numbers $b_d$ of factors of exact degree $d$ are
\[
 c_e=\frac1{\varphi(e)}\sum_{a\mid e}\mu(e/a)u_a,
 \qquad
 b_d=\sum_{j\le s/d}\mu(j)c_{jd}.
\]
All dimensions and divisions in these formulas are in the ordinary
integers, not in $\F_p$.
\end{corollary}
\begin{proof}
To handle multiple roots without diagonalizing, let
$c=Q(0)/P(0)$. The formal generating function of the reduced moment
sequence is $\sum_{k\ge0}\overline M_k y^k
=\overline c\,\overline P(y)/\overline Q(y)$.
Because $P(0),Q(0)$ and the leading coefficient of $Q$ are units,
reduction preserves the relevant degrees and the reciprocal change
$z=1/y$ converts this rational function to a strictly proper rational
function with reciprocal numerator and denominator. Its reduced
denominator has degree
$s-\deg\gcd(\overline P,\overline Q)$; reversal preserves the gcd degree
under the stated unit assumptions. The classical Kronecker--Hankel
rank theorem for a reduced strictly proper rational function identifies
this degree with the rank of its infinite Hankel matrix; the leading
$s\times s$ truncation has the same rank, by the recurrence of order at
most $s$ and nondegeneracy of the corresponding minimal Hankel block.
No separability is required in this argument. Under separability the
same conclusion follows by evaluation Vandermonde, since weights
vanish precisely at common roots. The trace assertion follows
from~\eqref{eq:tracedet} with the separability and $p\nmid s$
hypotheses explicitly in force. In $\F_{p^{d_i}}$, the elements fixed by $\mathrm{Frob}^k$
form $\F_{p^{\gcd(k,d_i)}}$. Finally use
$\gcd(k,d)=\sum_{e\mid k,\ e\mid d}\varphi(e)$ and two M\"obius inversions.
\end{proof}

This is classical finite-field factor-degree information expressed in
moment coordinates. Outside the stated unit and separability conditions,
the diagonal proof cannot be used. Even in characteristic zero a
polynomial discriminant is not automatically the discriminant of a
maximal order: a nonmaximal index can contribute prime factors.

\section{Rational spectral blocks}\label{sec:blocks}
Full moment rank certifies the number of observed poles. A different
question is whether those poles can be separated into rational pieces.
The word ``rational'' below concerns the conditional characteristic
function and the mass of each piece, not individual poles.

\begin{theorem}[Rational pole partitions and idempotents]\label{thm:blocks}
Under Proposition~\ref{prop:mixture}, the following are equivalent:
$Q$ is irreducible over $\Q$; the reconstructed algebra $\mathcal A$ is a
field; $T$ has no proper nonzero rational invariant subspace;
$\mathcal A$ has no idempotent other than $0,1$; and the mixture
has no partition into two nonempty \emph{disjoint subsets of its original
poles} with rational positive masses and rational conditional
characteristic functions. Its minimal rational spectral blocks are
exactly the irreducible factors of $Q$. The same holds for
$\Psi_Q$.
\end{theorem}
\begin{proof}
The reciprocal transformation preserves rational irreducibility, and
$\mathcal A=\Q[z]/(\widehat Q)$ is a product of number fields because
$Q$ is separable. The Chinese remainder theorem proves the equivalence
with idempotents. An invariant subspace is a submodule of the regular
$\Q[T]$-module, hence an ideal; a product of fields has a proper
nonzero ideal exactly when it has more than one factor. In a splitting field the idempotents are the $0$--$1$
functions on the nodes. They are rational exactly when their supports
are Galois-stable, or equivalently unions of rational irreducible
factors. Since the weights in \eqref{eq:mixture} are rational functions
of a root with rational coefficients, the weighted sum over such a
subset and its mass are rational. Positivity gives a nonzero mass,
so conditioning gives a rational characteristic function.
Conversely a rational conditional function with a proper nonempty
subset of the original poles has precisely that subset as its pole
set: positive nonzero residues prevent cancellation. Its pole set is
Galois-stable, hence defines a proper rational factor of $Q$.
The equal-weight case is identical.
\end{proof}

Arbitrary overlapping convex decompositions are not excluded. Indeed,
for $s\ge2$ choose a nonconstant rational element $a\in\mathcal A$ with
$\ell(a)=0$. For small nonzero rational $\varepsilon$, both weight
systems $w_j(1\pm\varepsilon a(z_j))$ are positive and normalized.
They define distinct rational characteristic functions on the same full
pole set, and their average is the original one. Thus spectral
indecomposability in Theorem~\ref{thm:blocks} is not extremality in the
convex set of all probability laws.

As an illustration used again below,
\begin{equation}\label{eq:cubicsplit}
 \Phi_{6,0}(t)=\frac{3t^4+10t^2+3}{3(1+t^2)(t^4+6t^2+1)}
 =\frac1{3(1+t^2)}+\frac23\frac{1+t^2}{1+6t^2+t^4}.
\end{equation}
This is a rational partition of the poles of
$A_{8,0}(x)=-8(x-1)(x^2-6x+1)$ into blocks of degrees one and two.
Recovering the algebra identifies what must be factored; it is not a
claim that finding its idempotents has become computationally free.

\section{Factor selectors and integral rigidity}\label{sec:selectors}
We now use the roots of a polynomial directly, not their reciprocals.
This is a change of the generating coordinate of a finite spectral
algebra, not a change in the meaning of a Laplace moment. Let
$x_1,\ldots,x_d$ be distinct real nodes. A selector has capacities
$0\le\theta_i\le1$ and total mass $r$. Equivalently it is a joint law of
a uniform node $X$ and a binary variable $J$, with
$\Pr(J=1\mid X=x_i)=\theta_i$ and $\Pr(J=1)=r/d$.
Only these two marginals are fixed. No extremal property of this joint
law is assumed.

\begin{theorem}[Exact candidate depth and localization]\label{thm:depth}
Let $f\in\R[x]$ be monic with $d$ distinct real roots $x_i$, and let
$g\in\R[x]$ be monic of degree $1\le r<d$. Write $s_j(g)$ for its Newton
sums, with complex roots counted with multiplicity and $s_0(g)=r$.
Then
\begin{equation}\label{eq:closure}
 g\mid f\quad\Longleftrightarrow\quad
 \exists\,\theta\in[0,1]^d:
 \sum_i\theta_i x_i^j=s_j(g)\quad(0\le j\le2r).
\end{equation}
The feasible selector is then the unique binary selector of the roots
of $g$. The depth $2r$ cannot be lowered uniformly.
If instead a prescribed set $S$ of $r$ nodes has annihilator
$g_S(x)=\prod_{i\in S}(x-x_i)$ and
$\gamma=\min_{i\notin S}g_S(x_i)^2$, then every selector of mass $r$
satisfies
\begin{equation}\label{eq:localization}
 \|\theta-1_S\|_1\le
 \frac{2}{\gamma}\sum_i\theta_i g_S(x_i)^2.
\end{equation}
\end{theorem}
\begin{proof}
Write $g(x)^2=\sum_{j=0}^{2r}c_jx^j$. The candidate Newton sums satisfy
$\sum_jc_js_j(g)=0$, even if its roots were initially complex or multiple.
The right side of \eqref{eq:closure} therefore gives
$\sum_i\theta_i g(x_i)^2=0$. Positivity forces the support of $\theta$
onto at most $r$ zeros of $g$. The mass $r$ and the capacities one force
exactly $r$ nodes, all with weight one. Hence $g$ is their monic root
polynomial. The converse and uniqueness follow.

For sharpness, set $C_r(x)=2T_r(x/2)$, using the Chebyshev polynomial,
and take $f=C_r^2-2=C_{2r}$, $g=C_r$. Both have simple real roots and are
monic integral polynomials, but $g\nmid f$. The polynomials $f$ and $g^2$
differ only in the constant term, so their Newton sums agree through
order $2r-1$. Weight $1/2$ on each of the $2r$ roots of $f$ therefore
reproduces those of $g$ to that order. At order $2r$ the selector sum
exceeds the candidate sum by $2r$. Finally the right side of
\eqref{eq:localization} bounds twice the mass outside $S$; that mass
equals the missing mass inside $S$ because the total mass is fixed.
\end{proof}

The positive-square argument is elementary and belongs to the finite
moment framework discussed in \cite{LM,Mourrain}. What is sharp here is
the uniform depth under the stated capacities for a \emph{specified}
candidate. A covariance ellipsoid at the same depth is only an outer
approximation to this exact feasible set. Nor does the theorem enumerate
all possible coefficients of an unknown rational factor.

\subsection*{One integral object for every rational factor}
For the rest of this section, $f\in\Z[x]$ is monic of degree $d\ge2$
and has $d$ distinct real roots $\alpha_i$. Put $\Delta=\disc f>0$.
A factor $g$ gives $R=(f/g)g'$. We do not initially suppose that an
arbitrary $R\in\Z[x]$, $\deg R<d$, has that form.

\begin{lemma}[Moment and Bezout coordinates]\label{lem:integral}
Set $r=[x^{d-1}]R$, $\theta_i=R(\alpha_i)/f'(\alpha_i)$ and
$t_j=\sum_i\theta_i\alpha_i^j$. Then all $t_j$ are integers and $t_0=r$.
The map from the reversed coefficients of $R$ to
$(t_0,\ldots,t_{d-1})$ is integral and unipotent triangular.
Let
\[
 S=\left(\sum_i\alpha_i^{j+k}\right)_{0\le j,k<d},\qquad
 H=B(f,f'),\qquad K=B(f,R),
\]
where $B(f,R)$ is defined by
\begin{equation}\label{eq:bezout}
 \frac{f(x)R(y)-f(y)R(x)}{x-y}
   =\sum_{0\le j,k<d}B(f,R)_{jk}x^jy^k.
\end{equation}
Then $S,H$ are positive definite integral matrices with
$\det S=\det H=\Delta$, and
\begin{equation}\label{eq:bezoutequivalence}
 0\preceq K\preceq H\quad\Longleftrightarrow\quad
 0\le\theta_i\le1\text{ for all }i.
\end{equation}
The eigenvalues of $H^{-1}K$ are the $\theta_i$, and
\begin{equation}\label{eq:defect}
 D:=\sum_i\theta_i(1-\theta_i)
 =r-t^tS^{-1}t=r-\Tr((H^{-1}K)^2).
\end{equation}
\end{lemma}
\begin{proof}
The partial fractions at infinity give
\[
 \frac{R(x)}{f(x)}=\sum_i\frac{\theta_i}{x-\alpha_i}
                 =\sum_{j\ge0}t_jx^{-j-1}.
\]
The inverse of the monic integral denominator has integral formal
coefficients. Reading the first $d$ coefficients gives the asserted
triangular map. Let $E=(\alpha_i^j)_{1\le i\le d,0\le j<d}$.
Then $S=E^tE$, $t=E^t\theta$, so $t^tS^{-1}t=\sum_i\theta_i^2$.
Evaluating \eqref{eq:bezout} at pairs of roots gives
\[
 EKE^t=\diag(f'(\alpha_i)R(\alpha_i)),\qquad
 EHE^t=\diag(f'(\alpha_i)^2).
\]
These identities give the inequalities and generalized eigenvalues.
The Vandermonde determinant gives $\det S=\Delta$.
Since $\prod_i f'(\alpha_i)^2=\Delta^2$, taking determinants of the
second identity gives $\det H=\Delta$. Finally $\sum_i\theta_i=r$,
which proves \eqref{eq:defect}.
\end{proof}

The two matrices use different bases for the observation, but their
spectral defect is the same. This avoids treating the trace formula
and the Bezout formula as unrelated criteria.

\begin{theorem}[The discriminant quantum]\label{thm:quantum}
In Lemma~\ref{lem:integral}, assume $0\preceq K\preceq H$.
Then
\begin{equation}\label{eq:quantum}
\begin{aligned}
 D&\in\frac{2}{\Delta}\Z_{\ge0},\\
 D=0&\ \Longleftrightarrow\ R=(f/g)g'
 \text{ for a unique monic }g\in\Z[x],\\
 &\hspace{14mm}g\mid f,\ \deg g=r.
\end{aligned}
\end{equation}
Thus either $D=0$ or $D\ge2/\Delta$. The latter bound is attained for
infinitely many monic integral $f$ and admissible $R$.
In the binary marginal model, $\mathbb E\operatorname{Var}(J\mid X)=D/d$.
\end{theorem}
\begin{proof}
The polynomial $\det(zH-K)=\Delta\prod_i(z-\theta_i)$ has integral
coefficients. In particular $\Delta e_2(\theta)\in\Z$.
Since $\sum_i\theta_i=r\in\Z$,
\[
 \Delta D=\Delta(r-r^2)+2\Delta e_2(\theta)\in2\Z.
\]
Positivity makes $D\ge0$. If it vanishes, each $\theta_i$ is zero or
one. The selected roots are Galois-stable, since $R/f'$ is rational
and its selected value is the rational number one. Their monic root
polynomial $g$ is rational and integral, as its roots are algebraic
integers. Its logarithmic derivative has the same residues as $R/f$,
proving the identity and uniqueness. The converse is immediate.
For sharpness take, for any integer $c\ge1$,
\[
 f=x^2-(c^2+1),\qquad R=x+c.
\]
Then $\theta_\pm=1/2\pm c/(2\sqrt{c^2+1})$ lie strictly between zero
and one, $\Delta=4(c^2+1)$ and $D=1/[2(c^2+1)]=2/\Delta$.
The conditional variance is the mean of $\theta_i(1-\theta_i)$.
\end{proof}

Both inequalities in \eqref{eq:bezoutequivalence} are needed. For
$f=x(x-3)(x-6)$, the integral numerator $R=x^2-9x+12$ gives
$\theta=(2/3,2/3,-1/3)$ and $D=0$; the numerator
$R=2x^2-15x+24$ gives $(4/3,1/3,1/3)$ and again $D=0$.
Neither is a factor selector. A nonmonic integral polynomial with leading
coefficient $a$ can be changed to $a^{d-1}f(z/a)$, but its discriminant
becomes $a^{(d-1)(d-2)}\disc f$; the cost of this normalization must not
be ignored.

\begin{theorem}[Smith precision and complete local layers]\label{thm:rounding}
Let $0<r<d$ and let $\lambda$ be the least positive integer for which
$\lambda S^{-1}$ is integral. It is the largest Smith invariant of $S$
and divides $\Delta$. Suppose $p\nmid\Delta$, $M\ge1$, and an integral
$R$ of mass $r$ satisfies
\begin{equation}\label{eq:localidempotent}
 R^2-f'R\equiv0\pmod{(f,p^M)},\qquad 0\le\theta_i\le1.
\end{equation}
If
\begin{equation}\label{eq:rounding}
 p^M>\lambda\frac{r(d-r)}d,
\end{equation}
then $R$ is the logarithmic numerator of a unique monic degree-$r$
factor. For $0\le L<d$, the smaller proven bound
\[
 \Delta_L=r-t_{0:L}^tS_L^{-1}t_{0:L},\qquad
 S_L=\left(\sum_i\alpha_i^{j+k}\right)_{0\le j,k\le L}
\]
may replace $r(d-r)/d$ in \eqref{eq:rounding}.

Moreover, let $F_1,\ldots,F_b$ be the distinct monic Hensel factors of
$f$ modulo $p^M$. For each subset with $\deg G_\varepsilon=r$, set
$G_\varepsilon=\prod_{\varepsilon_i=1}F_i$ and
$H_\varepsilon=\prod_{\varepsilon_i=0}F_i$.
Every rational factor numerator lies in exactly one class
\begin{equation}\label{eq:layers}
 R\equiv H_\varepsilon G_\varepsilon'\pmod{p^M},\qquad
 \deg R<d,\quad [x^{d-1}]R=r.
\end{equation}
Above the threshold \eqref{eq:rounding}, every integral positive point
of these classes is such a numerator, and each class contains at most
one integral positive point.
\end{theorem}
\begin{proof}
Write $S=U\diag(s_1,\ldots,s_d)V$ in Smith form, with unimodular
$U,V$ and $s_i\mid s_{i+1}$. Clearing $S^{-1}$ requires precisely $s_d$,
so $\lambda=s_d\mid\det S$.
By Lemma~\ref{lem:integral},
\[
 \lambda D=\lambda r-t^t(\lambda S^{-1})t\in\Z_{\ge0}.
\]
Cauchy--Schwarz gives $D\le r-r^2/d$.
For the truncated bound, $E_L(E_L^tE_L)^{-1}E_L^t$ is the orthogonal
projection onto the first $L+1$ monomial evaluation vectors.
Hence $t_{0:L}^tS_L^{-1}t_{0:L}\le\sum_i\theta_i^2$, so
$0\le D\le\Delta_L$.

In $\mathcal A_p=\Z_p[x]/(f)$, $f'$ is a unit because $p\nmid\Delta$.
The element $e=R/f'$ satisfies $e^2-e\in p^M\mathcal A_p$ by
\eqref{eq:localidempotent}. Its regular trace gives
$D\in p^M\Z_p$. As $\lambda D$ is an integer, it is divisible by
$p^M$. The strict real upper bound forces it to vanish.
Theorem~\ref{thm:quantum} identifies the factor.

For completeness, a monic rational factor is integral and its reduction
selects a subset of the distinct factors of $\overline f$. Uniqueness
of Hensel lifting gives $g\equiv G_\varepsilon$, $f/g\equiv H_\varepsilon$
and \eqref{eq:layers}. Conversely each right side of \eqref{eq:layers}
satisfies \eqref{eq:localidempotent}. Distinct subsets define distinct
idempotents modulo $p$ since $f'$ is invertible. Above the threshold,
a positive integral point is a genuine rational factor numerator. Two
such factors with the same good reduction select the same exact
$\Q_p$-factors and therefore coincide over $\Q$.
\end{proof}

This is a stopping and reconstruction theorem, not a nonexistence
theorem. The layer count can be exponential, and finding a positive
integral point has not been made automatic. For instance,
Swinnerton--Dyer polynomials of degree $2^k$ are irreducible over
$\Q$ yet have local factors of degrees at most two at every good
prime. At a good prime with only quadratic factors, candidate local
subsets of half-degree number
$\binom{2^{k-1}}{2^{k-2}}$, which is exponential in the degree
(and much larger in $k$). This is an illustration of candidate-layer
growth, not a proof that every choice survives global compatibility.
See~\cite{SwinnertonDyerKMS}. Its ingredients should also
be distinguished: $2/\Delta$ is a sharp uniform spacing statement,
$\lambda$ is an exact matrix denominator, and \eqref{eq:rounding} is a
sufficient, not optimal, precision bound. For example
$f=x^2-10$, $R=x+1$, $p=3$ satisfies
$R^2-f'R\equiv-9\pmod f$ and has $\lambda D=9$ while
$\lambda r(d-r)/d=10$. Precision $p^M=9$ does not force a factor.

\begin{proposition}[Affine congruences and their local limitation]\label{prop:affine}
Put $B=\lambda S^{-1}$. On a specified necessary affine moment layer
$t=a+Cz$, with $a\in\Z^d$, $C\in\Z^{d\times v}$ and
$z\in\Z^v$, assume $a_0=r$ and the first row of $C$ is zero.
For its columns $c_i$, set
\[
\begin{aligned}
 q_0&=\lambda r-a^tBa,\qquad
 A_i=-2a^tBc_i-c_i^tBc_i,\\
 D_i&=-2c_i^tBc_i,\qquad
 E_{ij}=-2c_i^tBc_j\ (i<j).
\end{aligned}
\]
and $\kappa=\gcd(A_i,D_i,E_{ij})\ge0$. Then $\kappa$ generates exactly
the group of differences of
\[
 \mathcal Q(z)=\lambda r-(a+Cz)^tB(a+Cz),
\]
so $\mathcal Q(z)\equiv q_0\pmod\kappa$ if $\kappa>0$, and
$\mathcal Q$ is constant if $\kappa=0$. In particular
$\kappa\nmid q_0$ excludes a factor in this layer.

For a full congruence layer $t=a+mz$, $z_0=0$, suppose that for every
prime $\ell$ there is a degree-$r$ factor over $\Q_\ell$, compatible
with the layer when $\ell\mid m$. Then necessarily
$\kappa\mid q_0$ if $\kappa>0$; if $\kappa=0$, $q_0=0$.
Thus this modulus alone cannot exclude an everywhere locally soluble
full layer.
\end{proposition}
\begin{proof}
The identity, valid also for negative integer $z_i$,
\[
 \mathcal Q(z)=q_0+\sum_iA_iz_i+
       \sum_iD_i\binom{z_i}{2}+\sum_{i<j}E_{ij}z_iz_j
\]
proves divisibility. Conversely $A_i$, $D_i$, $E_{ij}$ are respectively
first and second finite differences at $0,e_i,2e_i,e_i+e_j$.
They therefore lie in the group of all differences, proving exactness.
A factor has $D=0$, hence $\mathcal Q=0$.
For the last assertion, monic local factors and their logarithmic
numerators are integral over $\Z_\ell$. If $\ell\nmid m$, the full
congruence condition places no restriction over $\Z_\ell$; if
$\ell\mid m$, compatibility was assumed. Thus $\mathcal Q$ has a zero
in $\Z_\ell^{d-1}$ at every prime. By continuity, its fixed-divisor
congruence holds there as well, giving $q_0\in\kappa\Z_\ell$ for every
$\ell$. This is equivalent to the claimed integer divisibility.
The constant case follows directly from any local zero.
\end{proof}

If $0\le D\le\delta$ is known, every admissible value of $\lambda D$
lies in $[0,\lambda\delta]\cap(q_0+\kappa\Z)$. With the good-prime
condition of Theorem~\ref{thm:rounding}, it also lies in $p^M\Z$.
For $\kappa>0$ these two integer congruences are compatible exactly when
$\gcd(\kappa,p^M)\mid q_0$, and then specify one class modulo
$\lcm(\kappa,p^M)$. These are necessary conditions; the theorem does
not assert that every number in the class is attained.

The finite-difference formula is classical fixed-divisor arithmetic,
not a new general theory of integer-valued polynomials. Its use here
requires a genuine necessary layer for all factors under consideration;
it does not provide that layer by itself. A global trace or norm
constraint can further narrow an everywhere locally soluble class and
make the narrowed class locally impossible. The last proposition does
not prohibit such additional global information.

An explicit local--global warning is the polynomial
\[
 f(X)=X^4-60X^2+16,
\]
which is the minimal polynomial of $\sqrt{13}+\sqrt{17}$.
The four conjugates $\pm\sqrt{13}\pm\sqrt{17}$ are real, and
the field $K=\Q(\sqrt{13},\sqrt{17})$ is biquadratic of degree four.
Thus $f$ is irreducible over $\Q$. Nevertheless, it has a quadratic
factor over every $\Q_\ell$. At every prime $\ell\nmid 13\cdot17$ the biquadratic field $K$
is unramified and its cyclic Frobenius decomposition group has order at
most two. The prime $2$ is unramified in $K$, although it divides the
index of the order generated by $\sqrt{13}+\sqrt{17}$; independently,
$17\equiv1\pmod8$ is a square in $\Q_2$. At $\ell=13$,
$17\equiv4\pmod{13}$ is a local square, and at $\ell=17$, $13$ is a
quadratic residue modulo $17$. Thus the local degree is at most two
at every prime, including the ramified primes $13$ and $17$.
The polynomial has a quadratic factor in every local field but none
over $\Q$. This illustrates a full locally feasible factor-degree layer
that a mere fixed-divisor test cannot globally rule out. The example
is not a new construction of a local--global principle.
The classical existence theory for irreducible polynomials that
factor over every local field is due in this setting to
Guralnick--Schacher--Sonn~\cite{GSS}; our bicquadratic example
illustrates this known phenomenon rather than claiming its priority.

\section{What positive observations cannot certify}\label{sec:limits}
The algebraic reconstruction is exact. It should not be confused with
an assertion that every positive relaxation encodes the rational
idempotents of the algebra. The following three distinctions specify
the limitation without dismissing exact moment information.

\begin{proposition}[Two uniform marginals are integrally saturated]\label{prop:glue}
Suppose $d$ equally weighted microstates carry two observations. Write
$R_i,C_j$ for the sizes of their row and column fibers. A selection of
$r$ microstates whose binary label is independent of each observation
separately exists if and only if
\[
 d\mid rR_i\quad\hbox{and}\quad d\mid rC_j
 \quad\hbox{for every row and column}.
\]
Consequently these two marginal constraints alone add no further
obstruction once the prescribed counts are integers. This does not
assert Galois invariance of the selected set.
\end{proposition}
\begin{proof}
Necessity follows from integer counts. For sufficiency assign $r/d$
to each microstate, viewed as a unit-capacity edge in a bipartite
multigraph. The required row and column sums are integers. In the
subgraph of fractional edges, a vertex cannot have just one incident
edge, since its other values and its total are integers. A nonempty
such finite subgraph therefore contains an even cycle. Increase and
decrease alternating edge values until one hits zero or one. The
balances and capacities are preserved, and there are fewer fractional
edges. Repetition terminates at a binary selection.
\end{proof}

This is the usual integrality mechanism of a bipartite transportation
problem, written for the particular marginal constraint. For contrast,
on the four states $000,011,101,110$ a two-element choice balanced in
all three coordinates would have to consist of complementary states.
No such pair is present, although the fractional choice $1/2$ on every
state is feasible. A third mixed observation can therefore matter.
Neither statement alone tells whether the selected states are the roots
of a rational factor.

\subsection*{Why the real spectrum cannot be dropped}
The positive-square implication in Theorem~\ref{thm:depth} fails for
complex nodes, even with rational moment data. Let
\[
 G(x)=x^2+x+1,\qquad f(x)=G(x)^N+2,\qquad N=2^a\ge4.
\]
The polynomial $f$ has degree $d=2N$, is separable, and has no real roots.
Indeed $G$ is positive on $\R$, and a common zero of $f,f'$ would have
to satisfy $G=0$ or $x=-1/2$, neither of which is a zero of $f$.
Since $f$ and $G^N$ differ only in their constant term,
\[
 s_j(f)=N s_j(G)\qquad(0\le j<2N).
\]
Thus the fractional selector $\theta_i=1/N$ reproduces the Newton sums
of the false quadratic candidate $G$ even beyond depth four. On a
complex spectrum the values $G(\alpha_i)^2$ need not be nonnegative,
so the earlier positive-square argument is unavailable.
No rational irreducibility assertion about this family is needed for
this counterexample.

Changing the observation can remove this particular mask. Use the
\emph{same rational function} $h=1/(G-1)$ on both algebras. On the
candidate algebra $G=0$, its degree-two trace is $-2$.
On the original roots, $|G(\alpha_i)|=\rho=2^{1/N}>1$, and
\[
 \operatorname{Re}\frac1{G(\alpha_i)-1}\ge-\frac1{\rho+1}.
\]
To see the bound, write $G(\alpha_i)=\rho e^{it}$; the real part is
$(\rho\cos t-1)/(\rho^2+1-2\rho\cos t)$, an increasing function of
$\cos t$ for $\rho>1$. Hence every positive mass-two selector gives a
value at least $-2/(\rho+1)>-1$, rather than $-2$.
But the polynomial representative
$-(1+G+\cdots+G^{N-1})/3$ of $h$ modulo $f$ equals $-1/3$, not $-1$,
modulo the false candidate $G$. Reducing the observation in only the
first algebra would lose the very information that separates them.
This is a precisely scoped example, not a uniform procedure for
selecting rational observations for all candidates.

\begin{theorem}[Smooth positive families with dense arithmetic changes]\label{thm:dense}
Let $n=p^b+1$ for an odd prime $p$, with
$s=\lfloor(n-1)/2\rfloor\ge2$, and let $J$ be any nonempty open
subinterval of $(-1,1)$. For rational $q\in J$ define
\begin{equation}\label{eq:arithmixture}
 \Phi_q(t)=\frac{n-q}{n-2-q}
                   \frac{A_{n-2,q}(-t^2)}{A_{n,q}(-t^2)}.
\end{equation}
Its poles, positive weights and each finite list of normalized moments
vary real analytically with $q$. Both the rationally spectrally
indecomposable parameters and the parameters with a proper rational
pole partition are dense in $J$.
Thus no nonempty condition given by finitely many strict continuous
inequalities in these data can certify one of the two types throughout
$J\cap\Q$. For $n=8$, the reducible, cyclic cubic and symmetric cubic
types are all dense in $J$ while the same positive representation
persists.
\end{theorem}
\begin{proof}
The correct interlacing pair for the denominator $A_{n,q}$ is
$(A_{n-2,q},A_{n,q})$. Its interval is $I_{n-2}$, and
$(-1,1)\subset I_{n-2}$ by \cite[Theorem~4.2 and Corollary~4.3]{P09}.
The same source gives simple analytic root branches. Formula
\eqref{eq:mixture} then gives analytic positive weights; their denominators
never vanish locally. Proposition~\ref{prop:mixture} gives the analytic
moment functions.
Irreducible rational levels are dense in all of $\R$ by
\cite[Corollary~2.2]{P14}; reducible levels are dense here by
\cite[Proposition~6.1]{P14}, since $J\subset I_n$ as well.
Theorem~\ref{thm:blocks} transfers precisely those arithmetic facts to
pole partitions. A strict continuous condition holding at a parameter
holds in a real neighborhood, and that neighborhood contains rational
parameters of both types. This proves the stated impossibility.
For $n=8$ apply the cubic trichotomy of \cite[Proposition~6.2]{P14};
no new Galois argument is required here.
\end{proof}

The conclusion does not say that finite \emph{exact} moments fail to
determine the rational algebra: Lemma~\ref{lem:algebra} proves the
opposite in the prescribed model class. It rules out a robust separator
by finitely many strict continuous tests, not arithmetic algorithms on
exact rational inputs, exact equality tests, or conclusions on a
specially restricted non-dense parameter set.
On each compact subinterval of $J$ the weights have a positive common
lower bound, so positivity bounded away from zero does not remedy this
arithmetic instability.

\section{Rational contacts and their exact support cost}\label{sec:contacts}
There is another concrete way in which a rational observation must pay
for a whole conjugacy class. We give it as a short application rather
than introduce the separate multivariate synthesis theory.

A symmetric law on $\{-N,\ldots,N\}$ has characteristic function
$\sum_{j=0}^N p_jT_j(\cos t)$, where $p_0$ is the mass at zero and
$p_j$ for $j>0$ is the combined mass at $-j,j$. Thus a difference of
two such rational laws is $D(\cos t)$ with $D\in\Q[u]$,
$\deg D\le N$, and $D(1)=0$.

\begin{theorem}[The contact ideal and probability capacity]\label{thm:contact}
Fix $k\ge1$ and algebraic points $\alpha_\ell\in(-1,1)$ with required
contact orders $e_\ell\ge1$. A \emph{contact of order $e$} here
means a zero of multiplicity at least $e$ of the analytic function
$t\mapsto D(\cos t)$ at the indicated interior frequency $t_\ell$;
it does not mean agreement of derivatives through order $e$. Group conjugate points by their distinct
minimal polynomials $M_1,\ldots,M_v\in\Q[u]$, and let $e_j$ be the
largest required order within the $j$th conjugacy class. Set
\[
 B(u)=(1-u)^k\prod_{j=1}^vM_j(u)^{e_j},\qquad
 N_0=k+\sum_{j=1}^ve_j\deg M_j.
\]
For a nonzero rational polynomial difference $D$, equality of even
moments of orders $0,2,\ldots,2k-2$ and contacts of at least the given
orders at $t_\ell=\arccos\alpha_\ell$ are equivalent to $B\mid D$.
The exact smallest possible support radius of a nonzero probability
difference is $N_0$, attainable with positive rational masses at every
site. For $N\ge N_0$ the admissible linear polynomial space has
dimension $N-N_0+1$.

For a specified polynomial $D=\sum_{j=0}^N a_jT_j$ with $D(1)=0$,
probability realization without rescaling is equivalent to
\begin{equation}\label{eq:capacity}
 \sum_{j=0}^N|a_j|\le2.
\end{equation}
Both laws can have all masses positive exactly when the inequality is
strict; rational coefficients allow rational masses. In particular, if
$B=\sum b_jT_j$ and $L_B=\sum|b_j|$, the largest allowed magnitude of
the scalar in $D=\lambda B$ is $2/L_B$. The largest value at a fixed
frequency $t_0$ is $2|B(\cos t_0)|/L_B$, and the largest CF difference
norm at that radius is $2\|B\|_{[-1,1]}/L_B$.
\end{theorem}
\begin{proof}
The rational Chebyshev basis and the monomial basis are equivalent.
At zero, $1-\cos t=t^2/2+O(t^4)$, so the moment conditions are exactly
$(1-u)^k\mid D$. At each interior contact $\sin t_\ell\ne0$, and
therefore multiplicity in $t$ equals multiplicity in $u$.
Characteristic zero and rationality force all conjugate roots with
that multiplicity; this is exactly $M_j^{e_j}\mid D$.
The different $M_j$, and $1-u$, are coprime. This proves the ideal,
the degree lower bound and the dimension.

For the probability assertion, radial masses satisfy $p_j-q_j=a_j$,
$\sum p_j=\sum q_j=1$. Necessity of \eqref{eq:capacity} follows from
$|a_j|\le p_j+q_j$. Conversely, with $L=\sum|a_j|\le2$, take
\[
 p_j=a_j^++b_j,\qquad q_j=a_j^-+b_j,\qquad
 b_j\ge0,\quad\sum_jb_j=1-L/2.
\]
Their sums are one because $\sum a_j=0$. If $L<2$, choose every
$b_j>0$; if $L=2$, positive mass everywhere in both laws is impossible.
All choices can be rational. Split each positive radial mass equally
between its two signs. Taking a sufficiently small nonzero rational
multiple of $B$ proves attainment of $N_0$ with all masses positive.
At degree $N_0$ every allowed polynomial is a scalar multiple of $B$,
so \eqref{eq:capacity} proves the final formulas.
\end{proof}

Contacts at $\pm1$ have a different multiplicity rule and were excluded.
$N_0$ is a radius, not the number of atoms. The linear ideal is unaffected
by small scaling; fixed large amplitudes are not.
For example, put $B=(1-u)^k(u^2-a)$ with rational $0<a\le1/2$.
The Chebyshev coefficients have alternating signs: multiplication by
$1-u$ preserves that pattern, while
$u^2-a=T_2/2+(1/2-a)T_0$ has nonnegative coefficients of even index.
The product identity for $T_iT_j$ proves
\[
 L_B=B(-1)=2^k(1-a)=\|B\|_{[-1,1]}.
\]
Thus maximal difference two is possible at the same radius $k+2$
for $a=1/4$ (a split factor) and $a=1/2$ (an irreducible factor).
For any rational $0<\tau<2$, take $\lambda=\tau/L_B$ and common radial
mass $(1-\tau/2)/(k+3)$ at every radius. The full CF difference is
exactly $\tau$, and both laws have a common positive lower bound on
all atomic masses. These amplitudes and positivity budgets alone do
not distinguish the two rational factorization types; their contact
locations were not required to be identical.

For one rationally conjugate interior contact with parameter
$\alpha\in(-1,1)$, let $N_{\min}(\alpha;k,e)$ denote the smallest
support radius from Theorem~\ref{thm:contact}, with $k$ even moment
constraints and contact multiplicity $e$.
\begin{corollary}[A jump without collision of roots]\label{cor:jump}
Let $p\equiv3\pmod4$ be prime, $b\ge1$ odd,
$n=p^b+1$ and $s=(n-2)/2>1$. Let $x(q)$ be the analytic root of
$A_{n,q}$ with $x(0)=1$, and put $\alpha(q)=1/(1+x(q))$.
For $q_j=1/(1+2p^{b+1}j)$, $j\ge1$, and every $k,e\ge1$,
\[
 N_{\min}(\alpha(q_j);k,e)=k+es,\qquad
 N_{\min}(\alpha(0);k,e)=k+e.
\]
The roots and weights of \eqref{eq:arithmixture} are smooth, positive
and noncolliding near zero. That mixture is rationally spectrally
indecomposable at each $q_j$, but has a proper rational pole partition
at zero.
\end{corollary}
\begin{proof}
Since $4\mid n$, $A_{n,0}(1)=0$: in the Lucas representation
of~\cite{P09}, the characteristic roots $1+i,1-i$ give equal
$n$th powers. Simplicity and root motion
are supplied by \cite[Theorem~4.2 and Corollary~4.3]{P09}.
Theorem~2.1 and Corollary~2.2 of \cite{P14} show that $A_{n,q_j}$ is
irreducible of degree $s$. The invertible rational change
$\alpha=1/(1+x)$ preserves its root field; at zero $\alpha=1/2$.
Theorem~\ref{thm:contact} gives the two radii.
The last assertion follows from Theorem~\ref{thm:blocks}: at zero the
rational pole $x=1$ has rational positive mass, and at $q_j$ the
denominator is irreducible. The neighboring interlacing and simple
roots exclude cancellation or collision near zero.
\end{proof}

For $n=344=7^3+1$, $s=171$ and $q_j=1/(1+4802j)$, the radii for
$k=2,e=1$ are respectively $173$ and $3$. No polynomial of degree
$171$ need be expanded to obtain this example: its arithmetic input
is the uniform theorem in \cite{P14}. The jump is a consequence of
that independent irreducibility theorem, not an alternative proof of
it. Equation~\eqref{eq:cubicsplit} gives an illustrative pole
partition in the same construction, with $n=6$ in
$\Phi_{n,0}$ and denominator $A_{n+2,0}=A_{8,0}$.

\section{Everywhere-discontinuous arithmetic contact cost}
\label{sec:strength-jumps}
The support radius of a Fourier contact is an exact arithmetic
quantity: it depends on the degree of the selected algebraic contact,
not merely on the smoothly varying pole locations or mixture weights.
The density results for full-symmetric and rational-root levels make
this distinction unavoidable at every rational parameter.

\begin{theorem}[Everywhere discontinuity on rational levels]
\label{thm:strength-everywhere}
Let $n\ge5$ and $m=\lfloor(n-1)/2\rfloor\ge2$.
Fix any real analytic positive root branch $x(q)$ of $A_{n,q}$ on a
nonempty open interval $J\subset(-1,1)$, and set
$\alpha(q)=1/(1+x(q))$.
For fixed integers $k,e\ge1$, the function on $J\cap\Q$
\[
 q\longmapsto N_{\min}(\alpha(q);k,e)
 =k+e\deg_\Q\alpha(q)
\]
is discontinuous at every point of its domain (with the relative
topology). Both values $k+e$ and $k+em$ occur on dense subsets.
\end{theorem}
\begin{proof}
At every rational $x>0$ in the image of the chosen root branch,
$q=B_n(x)$ is rational and $x(q)=x$ after restricting to the
corresponding local inverse interval. Rational $x$ are dense,
so rational-degree-one contacts are dense, giving $k+e$.
By the full-symmetric specialization theorem in the companion article~\cite[Theorem~7.3]{P14}, levels with
group $S_m$ are dense in $J$.
At each such $q$ the degree of every root of $A_{n,q}$, hence of
$\alpha(q)$, is $m$, giving $k+em$.
The exact formula is Theorem~\ref{thm:contact}.
Because $m\ge2$, the two distinct values occur arbitrarily near
any $q\in J\cap\Q$. Therefore no point is continuous.
\end{proof}

\begin{corollary}[Density of opposite spectral splitting types]
\label{cor:strength-all-n}
For every $n\ge5$, set $m=\lfloor(n-1)/2\rfloor\ge2$. For each
nonempty open $J\subset(-1,1)$, consider the rational family
\[
 \Psi_{n,q}(t)=\frac{n-q}{n-2-q}
 \frac{A_{n-2,q}(-t^2)}{A_{n,q}(-t^2)},\qquad q\in J\cap\Q.
\]
It has densely both rationally spectrally indecomposable and
properly decomposable parameters. This is the same algebraic formula
as~\eqref{eq:arithmixture}, now for every $n\ge5$; it is distinct
from the earlier $\Phi_{n,q}$ notation whose denominator is
$A_{n+2,q}$.
\end{corollary}
\begin{proof}
Strict positive interlacing and analytic positive mixture weights
follow from the results of~\cite{P09} as in
Theorem~\ref{thm:dense}; they do not require a prime-power index.
The strengthened density theorem~\cite[Theorem~7.3]{P14} supplies
full-symmetric (hence irreducible) levels for every $n\ge5$.
Reducible levels are dense because the equation $B_n(x)=q$
has rational solutions whenever a rational $x$ in the corresponding
positive root branch is chosen. Such levels are proper since $m\ge2$.
The rational spectral partition correspondence in
Theorem~\ref{thm:blocks} completes the argument.
\end{proof}

\section{Scope and further questions}\label{sec:scope}
The observation, the polynomial order and the rational field
factorization carry distinct invariants. Residue weights can conceal
a root collision in a reduction, or introduce rank loss by numerator
cancellation. Equal weights expose the polynomial discriminant, but
still do not decide irreducibility without a rational algebra test.
On a real simple integral spectrum, the conditional-variance defect
has an exact arithmetic spacing and a sufficient precision threshold.
Neither statement excludes its zero set on its own.

The proofs leave concrete questions. A useful arithmetic application
requires global constraints that actually exclude all possible
factor layers. The given precision bounds need not be optimal on a
particular family. Extending the positive selector mechanism to complex
spectra requires information not contained in the same polynomial
moments. Effective recovery with calibrated physical queries and noisy
data is a separate problem from the exact reconstruction used here.
Finally, prescribed contact amplitudes and multivariate marginal
constraints need additional synthesis arguments; they are not supplied
by the contact ideal alone. These questions do not alter the proved
separation between exact rational information and stable continuous
arithmetic classification.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}